\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=6.5in,vmargin=0.96in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{pdftitle={The first failure of Van Voorhis's two-value formula},
 pdfauthor={Anton Totomanov},
 pdfsubject={Comparator networks, two-value pruning and localized Kraft inequalities}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\clog}[1]{\lceil\log_2 #1\rceil}
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\title{The first failure of Van Voorhis's two-value formula}
\author{Anton Totomanov\\
\small Independent Researcher \quad $\cdot$ \quad ORCID: \href{https://orcid.org/0009-0006-9055-602X}{0009-0006-9055-602X}\\
\small \texttt{totomanov@protonmail.com}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A network of 183 comparators delivers the two largest of 93 keys to fixed
outputs in order. Together the two keys touch at most 15 comparators,
one fewer than Van Voorhis's proposed lower bound. The construction
lets the runner-up rejoin the tournament for the maximum and lose to
the same key twice. We prove that 93 is the first exception and the only
one through 512 inputs. A localized Kraft inequality bounds the savings
from such returns and yields an integer dynamic program. Lean 4 verifies
the classification independently of prior sorting bounds. Combining it
with Tomar's bounds at 19 and 20 inputs gives lower bounds of 252, 358
and 364 comparators for sorting 48, 63 and 64 keys, respectively.
\end{abstract}

\section{Two paths in a comparator network}
A comparator sends the smaller and larger of two keys to designated
low and high wires. A network is a fixed sequence of such operations
on pairs of distinct wires. Suppose it delivers the maximum and the
runner-up to two fixed, distinct outputs in that order. How many
comparators must the two keys touch between them, counting each
meeting once?

Take distinct keys. Replacing the maximum by 2, the runner-up by 1
and every other key by 0 preserves both paths, since this relabelling
commutes with minimum and maximum. Write $c_N(x,y)$ for the number
of comparators that see a positive input when 2 starts at $x$ and 1
at $y$. For $n\ge2$ put
\[
 P(2,n)=\min_N\max_{x\ne y}c_N(x,y),
\]
where $N$ ranges over the networks just described on $n$ wires.
Sorting the remaining outputs changes neither path. Thus $P(2,n)$
also measures how many gates one can always remove from a sorter
by fixing the two largest inputs.

Let $B$ be a full binary tree with $n$ leaves. Measure depth from
the root and height from the deepest descendant, both in edges.
At each internal vertex $v$ of depth $d_v$, let $l_v,r_v$ be its
child heights. Define
\[
 a_v=d_v+1+l_v+r_v,\qquad
 f(B)=\sum_{v\text{ internal}}2^{a_v},\qquad F(n)=\min_B f(B).
\]
Van Voorhis~\cite{vv} proposed $P(2,n)\ge\clog{F(n)}$.
Mericanii~\cite{audit} identified a gap in the proof.
Tomar~\cite{tomar} established equality for $3\le n\le32$.

\begin{theorem}\label{main}
For every $2\le n\le512$ with $n\ne93$, we have
$P(2,n)=\clog{F(n)}$. At the exception,
\[
 P(2,93)=15<16=\clog{F(93)},\qquad F(93)=32\,832.
\]
\end{theorem}

\section{How a second meeting saves a comparison}
\paragraph{The tournament bound.}
Run a tournament on $B$ and set aside each loser.
If the two largest keys meet at $v$, their paths to $v$, the meeting
and the rest of the maximum's path cost at most $a_v$.
A second tournament finds the largest loser, giving the loser at $v$
a path of length at most $L-a_v$ provided
\[
 \sum_v 2^{-(L-a_v)}=2^{-L}f(B)\le1.
\]
Indeed, assign nodes at the requested depths in increasing order.
Earlier nodes exclude their descendants, and the inequality leaves
room for each new node. Prune unused branches and suppress unary
vertices to obtain the tournament. This proves $P(2,n)\le\clog{F(n)}$.

\paragraph{The narrow gap at 93.}
A leaf has sum zero. Joining trees of heights $l,r$ and sums $u,w$
gives height $1+\max(l,r)$ and sum
\begin{equation}\label{join}
 2(u+w+2^{l+r}).
\end{equation}
For each size, try all positive splits and retain the least sum at
each height. A taller tree whose sum is at least that of a shortest
tree can be discarded, since substitution never increases either
quantity at a parent. This gives $F(92)=32\,000$, $F(93)=32\,832$
and $F(94)=33\,088$. Thus even the best tree at 93 exceeds
$2^{15}$ by 64.

\paragraph{The modified tournament.}
Use wires 0 through 92, with the larger key sent to
the higher index. Split consecutive blocks as below and use perfect
trees on powers of two.
\[
 93=32+61,\quad 61=29+32,\quad 29=13+16,\quad
 13=5+8,\quad 5=1+4.
\]
The 13-leaf block occupies wires 32 through 44. Run its eight-leaf
side first. The last match on wires 41 through 44 leaves its loser
on wire 42. Call this key $z$. After the eight-leaf final, compare
$z$ with the singleton on wire 32. The smaller key can be discarded.
If it is $z$, it lost to two distinct keys. If it is the singleton,
it lies below both $z$ and the key that beat $z$.

Compare the survivor on wire 42 with the winner on wires 33 through
36, then compare the winner with the eight-leaf champion on wire 44.
Finish the tournament above this block. If $z$ is the runner-up,
the maximum must have beaten it on the four-leaf side. The two meet
again at the 13-leaf final. Its low output now serves two possible
sources of the runner-up.

\paragraph{Accounting for the return.}
The original five-leaf tree has sum $2(16+2^2)=40$.
The extra match raises the singleton height from 0 to 1, so this sum
becomes $2(16+2^3)=48$. The five-leaf height stays 3.
By~\eqref{join} the original tree has sum $32\,896$, and the change
at depth 4 costs $2^4(48-40)$. Removing the separate candidate
$z$ saves $2^{5+1+1+1}$. The remaining sum is exactly
\[
 32\,896+128-256=32\,768=2^{15}.
\]

The exponent at the 13-leaf final is $3+1+3+3=10$. This also
covers the return of $z$. The pair touches three gates through its
first meeting, two on the five-leaf side, one at the eight-leaf
final, one at the second meeting and three above it. For every other
first meeting the usual path count applies, with the extra match
counted on the singleton path.

Represent each of the $92-1=91$ remaining losers by its exponent
and wire index $(a,i)$. Repeatedly compare the two least pairs in
lexicographic order, replacing $(a,i),(b,j)$ by
$(1+\max(a,b),\max(i,j))$. At each step $a=b$. Otherwise dividing
the sum by $2^a$ would give an odd integer, whereas $2^{15-a}$ is
even. Each comparison therefore preserves the sum, and the final
pair is $(15,91)$. The network uses $92+1+90=183$
comparators. Direct simulation on all $93\cdot92$ probes gives
$(1,2)$ on wires $(91,92)$, with 176 probes of cost 14 and
$8\,380$ of cost 15.

\section{A localized Kraft inequality}
\paragraph{The maximum tree.}
Call a wire red at a given time if it can carry the maximum, and blue
otherwise. Initially all wires are red. A comparator with two red
inputs is a \emph{branch}, one with a single red input a \emph{pass}.
In either case only the high output is red. Tracing the unique final
red wire backwards gives a tree on the inputs with binary branches
and unary passes. Both kinds of vertex count towards depth and height.

Suppose all probes cost at most $L$. If the tree has height $h$, then
\begin{equation}\label{height}
 \clog n\le h\le L-\clog{(n-1)}.
\end{equation}
The first inequality counts leaves. For the second, put the maximum
at a deepest leaf and delete its path, splicing the other input of
each deleted comparator to its low output. The remaining network
must find the maximum of $n-1$ keys. Its maximum tree has a path of
length at least $\clog{(n-1)}$, all of whose gates are additional
to the $h$ already counted.

\paragraph{The weight of a meeting.}
Until their first meeting both keys take high outputs. Consequently
any branch $v$ can be their first meeting. Thereafter the maximum
follows the ancestors of $v$, and the runner-up takes the high
output unless it meets the maximum again. Let $\tau_v$ count its
subsequent comparisons that do not involve the maximum. Starting
at deepest leaves of the two children gives
\begin{equation}\label{weights}
 2^{a_v}\le x_v:=2^{L-\tau_v}\le 2^L.
\end{equation}
The choice of starting leaves changes neither continuation, so all
these constraints hold on the same tree.

Select a set $I$ of branches containing every branch ancestor of
each of its members. For a pass $q$, let $E_I(q)$ consist of those
strict branch ancestors $e\in I$ for which the child subtree of $e$
opposite $q$ contains a branch of $I$. Put
\[
 m_I(q)=\max_{e\in E_I(q)} 2^{d_e-d_q}x_e,
 \qquad \max\varnothing=0.
\]
\begin{lemma}\label{local}
Every such selection satisfies
\[
 \sum_{v\in I}x_v-\sum_{q\text{ pass}}m_I(q)\le 2^L.
\]
\end{lemma}
\begin{proof}
From the low output of each $v\in I$, trace the runner-up along
blue wires. At a blue-blue gate follow the high output. At a pass
on the maximum's path follow the low output. Stop at the runner-up
output or upon entering a pass $q$ off that path. Let $b_v$ count
only the blue-blue gates traversed.

For each fixed terminal the incoming traces satisfy
$\sum_v2^{-b_v}\le1$. To see this, send one unit of mass backwards
from that terminal. A pass has just one blue predecessor. At a blue-blue gate
split the mass equally from its high output and discard any mass on
its low output. Stop at branch low outputs. Each selected source
reaching the terminal receives $2^{-b_v}$, as claimed.

At the runner-up output $\tau_v=b_v$, so the traces ending there
have total weight at most $2^L$. At a stopping pass $q$, the runner-up
returns to the red tree. The vertices $q$ and $v$ are incomparable.
An ancestor pass would carry the maximum and a descendant pass
would precede $v$. The next meeting is therefore at their least
common ancestor $e$. The climb costs $d_q-d_e$ comparisons, including
$q$ and excluding $e$. The continuation from $e$ costs $\tau_e$
away from the maximum. Thus
\[
 x_v=2^{-b_v}2^{d_e-d_q}x_e\le2^{-b_v}m_I(q).
\]
Indeed $e\in I$ by closure, and $v$ witnesses the opposite-side
condition. Each terminal $q$ therefore receives total weight at
most $m_I(q)$. Adding the terminal bounds proves the claim.
\end{proof}

\paragraph{Example.}
In the network of Section~2 let $v$ be the branch at which
$z$ first loses, let $q$ compare $z$ with the singleton, and let $e$
be the 13-leaf final. The trace goes directly from $v$ to $q$,
so $b_v=0$. The low output of $e$ has five matches left in the
second tournament, giving $x_e=2^{15-5}$. Since $d_q=5$ and
$d_e=3$, the identity in the proof gives
\[
 x_v=2^{3-5}\cdot 2^{10}=256,
\]
exactly the weight saved by reusing the low output of $e$.

For the full set of branches this argument is related to Tomar's
balance inequality~\cite{tomar}. The restriction to $I$ matters when
we select a branch but none of its descendants. No selected trace from
the opposite child can then return through a pass below that branch,
so the branch contributes nothing to the price of any such pass.

\section{Optimizing the selection}
Fix $L$. In a subtree with $s$ leaves, exact height $h$ and root
depth $d$, the \emph{inherited price} is
\[
 p=\max_e 2^{d_e-d}x_e,
\]
over selected strict ancestors, initially zero. This ignores the
opposite-side condition and hence bounds the charge from above.
A pass at relative depth $j$ can inherit at most $2^{-j}p$ from
these ancestors. Moreover,
\begin{equation}\label{mass}
 \sum_{q\text{ pass in subtree}}2^{-j_q}\le2(1-s2^{-h}).
\end{equation}
Send unit mass down the subtree, halving it at each edge. A pass
loses half its incoming mass, and each leaf retains at least $2^{-h}$.

\paragraph{Recurrence.}
Let $D(s,h,d,p)$ be the minimum of the following candidate bounds.
An empty minimum is $+\infty$. Require $1\le s\le2^h$ and set
$D(1,0,d,p)=0$. For $h>0$ a pass gives the candidate
\[
 -p+D(s,h-1,d+1,p/2).
\]
For a branch take $a,b\ge1$ with $a+b=s$, heights $l,r\ge0$ with
$\max(l,r)=h-1$, and $x=2^k$ for every integer
$d+1+l+r\le k\le L$. Discard splits with an infeasible child.
Writing $p'=\max(p,x)/2$, take the candidate
\begin{equation}\label{choice}
 \max\left\{
 \begin{aligned}
 &x+D(a,l,d+1,p')+D(b,r,d+1,p'),\\
 &x-2p(1-s2^{-h})
 \end{aligned}\right\}.
\end{equation}

\begin{lemma}\label{dp}
For any network of budget $L$ whose maximum tree has height $h$,
$D(n,h,0,0)\le2^L$.
\end{lemma}
\begin{proof}
We show by induction that in each actual subtree with all branch
ancestors selected, one can select branches so that the local
contribution to the left side of Lemma~\ref{local} is at least $D$.
The guarantee holds for every selection outside the subtree, since
we charge all inherited ancestors even when they are ineligible.

A leaf contributes zero. At a pass the charge is at most $p$ and
the price halves. At a branch select the root. Continuing in both
children gives the first line of~\eqref{choice} by induction, since
$p'$ covers every ancestor including the root. Stopping here leaves
only inherited charges by the opposite-side condition, giving the
second line by~\eqref{mass}. We may choose the better selection.
The minimum over shapes and weights includes the actual root by
\eqref{weights}. Apply Lemma~\ref{local} to the resulting selection
at the root of the whole tree.
\end{proof}

All arithmetic is integral. Initially $p=0$. At height $h$ the
branch exponent satisfies $k\ge h$, so if $2^h$ divides $p$, then
$2^{h-1}$ divides either child price. This also holds at a pass.

\section{The finite calculation}
\begin{proof}[Proof of Theorem~\ref{main}]
Compute $U(n)=\clog{F(n)}$ by~\eqref{join}, replacing $U(93)$ by
15. Section~2 proves $P(2,n)\le U(n)$. The column $n$ below lists
all increases of $U$ after $U(2)=1$, with $L=U(n)-1$.
For each such $n$, put $h_0=\clog n$. The last three columns give
$D(n,h,0,0)$ for every height allowed by~\eqref{height}.
A dash marks an excluded height.
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $L$ & $2^L$ & $h_0$ & $h=h_0$ & $h=h_0+1$ & $h=h_0+2$\\
\midrule
3   & 2 & 4 & 2 & --- & --- & ---\\
4   & 3 & 8 & 2 & --- & --- & ---\\
5   & 5 & 32 & 3 & 36 & --- & ---\\
7   & 6 & 64 & 3 & 80 & --- & ---\\
9   & 7 & 128 & 4 & 168 & --- & ---\\
12  & 8 & 256 & 4 & 288 & --- & ---\\
17  & 9 & 512 & 5 & 784 & --- & ---\\
21  & 10 & 1\,024 & 5 & 1\,216 & --- & ---\\
28  & 11 & 2\,048 & 5 & 2\,112 & 2\,688 & ---\\
37  & 12 & 4\,096 & 6 & 4\,480 & --- & ---\\
49  & 13 & 8\,192 & 6 & 8\,704 & 10\,304 & ---\\
65  & 14 & 16\,384 & 7 & 16\,448 & 23\,616 & ---\\
94  & 15 & 32\,768 & 7 & 33\,088 & 44\,160 & ---\\
129 & 16 & 65\,536 & 8 & 73\,856 & 104\,576 & ---\\
172 & 17 & 131\,072 & 8 & 131\,584 & 171\,008 & ---\\
257 & 18 & 262\,144 & 9 & 327\,936 & 454\,912 & ---\\
321 & 19 & 524\,288 & 9 & 540\,672 & 655\,872 & ---\\
465 & 20 & 1\,048\,576 & 9 & 1\,056\,768 & 1\,277\,952 & 1\,676\,800\\
\bottomrule
\end{tabular}
\end{center}
Every admissible entry exceeds $2^L$, contradicting Lemma~\ref{dp}
for that budget. For $n=3,4$ the height interval is already empty.

Finally $P(2,n)$ is nondecreasing. Fix a smallest key on one input
of an $(n+1)$-wire network and delete its path, splicing each
remaining input through to the high output. The top two still reach
their prescribed outputs and their cost cannot increase.
Since $P(2,2)=1$, equality with the nondecreasing table $U$ at each
increase proves equality throughout. In particular the row at 65
forces cost at least 15 through 93, and the row at 94 rules out
extending the saving by even one input.
\end{proof}

\section{Consequences for sorting}
Let $S(n)$ be the minimum size of a network sorting all Boolean
inputs in nondecreasing order. This is equivalent to sorting arbitrary
keys by the zero-one principle~\cite{knuth}. Indeed, thresholding
between the two values of any output inversion commutes with every
comparator and preserves the inversion.

Fix the maximum at a deepest input, or fix both largest keys at a
pair of greatest cost. Delete the gates they touch. At a gate with
one fixed key, the other input continues through the low output.
At a meeting both wires disappear. The remaining outputs are sorted
for every ordering of the remaining keys, hence
\begin{equation}\label{prune}
 S(n)\ge\max\{S(n-1)+\clog n,\ S(n-2)+P(2,n)\}
 \qquad(n\ge3).
\end{equation}
Iterating the second term alone from $m$ to $m+2k$ adds
$\sum_{i=1}^k P(2,m+2i)$. In particular,
\[
 S(48)\ge S(20)+171,\quad
 S(63)\ge S(19)+282,\quad
 S(64)\ge S(20)+283.
\]
Starting instead at $S(2)\ge1$ or $S(3)\ge3$ gives 244, 352 and
356, respectively, without any external sorting bounds.

Using Tomar's $S(19)\ge76$ and $S(20)\ge81$~\cite{tomar} in
\eqref{prune} gives the following lower bounds for $S(m+i)$.
\begin{center}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$m$ & $i=0$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\midrule
33 &156&162&168&174&181&187&194&200\\
41 &207&213&220&226&233&239&246&252\\
49 &260&266&274&280&288&294&302&308\\
57 &316&322&330&336&344&350&358&364\\
\bottomrule
\end{tabular}
\end{center}
The same recurrence gives $S(128)\ge863$, $S(256)\ge1\,994$
and $S(512)\ge4\,546$.

\section{Verification and reproduction}
\paragraph{Integer computations.}
From the root of SortForge~\cite{sortforge}, run
\texttt{python3 paper/anc/two\_value.py} with Python 3.10 or later.
The script uses only the standard library. It constructs the gates,
simulates all ordered pairs, evaluates~\eqref{join} and the root
bounds, and prints the consequences of~\eqref{prune}. Append
\texttt{-{}-emit pair.json} to reproduce \texttt{paper/anc/two93.json}.
Each pair in \texttt{nw} lists the low wire first, with indices
starting at zero.

\paragraph{Lean 4.}
Run \texttt{lake build TwoValueExport} in the same directory.
The proofs use pure-core Lean~4.35.0 with zero external dependencies
and only the standard axioms \texttt{propext}, \texttt{Quot.sound}
and \texttt{Classical.choice}. The kernel checks the finite
certificates independently of the Python program.

In \code{proofs/TwoValue.lean}, \code{TwoValue.two93_counterexample}
proves the exact histogram for the specified network as well as the
two minima at 93. The proof of Theorem~\ref{main},
\code{TwoValue.two_value_theorem1}, also establishes that a tree
of height $\clog n$ attains $F(n)$ throughout the stated range.

The standalone statements in \code{proofs/palomar/TwoValue/Challenge.lean}
have proofs in \code{proofs/TwoValueExport.lean}.
In the namespace \code{TwoValueExport}, \code{two93_counterexample}
asserts existence with costs in $\{14,15\}$, omitting the histogram,
and \code{two_value_theorem1} gives the full classification.
The sorting theorems below quantify over Boolean sorters. Only the
last column requires Tomar's bounds.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Reduction & From two or three inputs & From 19 or 20 inputs\\
\midrule
\code{sort_48_ge_sort_20_add_171} & \code{sort_48_ge_244_unconditional} & \code{sort_48_ge_252}\\
\code{sort_63_ge_sort_19_add_282} & \code{sort_63_ge_352_unconditional} & \code{sort_63_ge_358}\\
\code{sort_64_ge_sort_20_add_283} & \code{sort_64_ge_356_unconditional} & \code{sort_64_ge_364}\\
\bottomrule
\end{tabular}
\end{center}

\end{document}